\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Counting points on cubics in real cyclotomic towers},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\title{\bfseries Counting points on cubics in real cyclotomic towers}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 26 December 2026}

\begin{document}
\maketitle
\begin{abstract}
We construct localisations of real cyclotomic towers where
one plane cubic family represents every computably enumerable
set with a unique witness pair.
A Gaussian norm gives descent, and a height estimate and
a sieve exclude additional pairs.
A negative square in the input allows further denominators
without changing any counts.
On a layer of degree \(n\), the inverted prime ideals can
have natural density \((n-1)/(2n)\).
Binary quadratics remain decidable on these same rings.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying few-variable equations and their
extensions and supplied earlier manuscripts. OpenAI's Codex
agents developed the mathematical arguments, wrote the text
and ran finite checks. The deductions here have not undergone
external peer review or formal verification.
{\small\tableofcontents}
\clearpage
\section{Introduction}

Poonen~\cite{Poonen03} constructed infinite sets of primes
for which Hilbert's tenth problem over the corresponding
subring of \(\Q\) is undecidable, including an example of
density one. Shlapentokh~\cite{ShTower133} studied definitions
and decision problems in subrings of algebraic extensions of
totally real fields. In another direction Sun and Xie
\cite[Theorem 1.1]{SX} give representations over the integers
with three unrestricted unknowns and one nonnegative unknown,
or with five unrestricted unknowns. In this paper the
inverted primes are part of the construction.

Earlier drafts obtained exact cubic counts on supports
chosen for individual number fields~\cite{Curve130}.
The real tower construction in~\cite{Tower134} used four
unknowns for the projected count on the whole tower.
Its two-variable statement on finite layers allowed a
finite exceptional list. We give one cubic family and a
single support on the tower and count entire pairs, including
at inputs allowed to vary over the ring.

Fix a finite set \(E\) of primes containing 2 and 3.
Write \(K\) for the compositum of the real cyclotomic
\(\Z_\ell\)-extensions of \(\Q\) for \(\ell\in E\).
For \(n\) supported on \(E\), the unique layer \(H_n\)
of degree \(n\) is cyclic. Indeed the factors of its Galois
group have pairwise coprime prime power orders. The union of
these layers is \(K\). Including 2 and 3 allows us to treat
any smaller set of directions by restriction.

\begin{definition}
For a set \(S\) of rational primes put
\(B_S=\mathcal O_K[1/q:q\in S]\).
A point over a unital subring \(D\subseteq B_S\) has all its
coordinates in \(D\). Put \(U_D=\{q:1/q\in D\}\). Then
\(D\cap\Q=\Z[1/q:q\in U_D]\) by B\'ezout's identity.
A sparsity bound is an unbounded nondecreasing computable
function \(b:\mathbb N\to\mathbb N\). We take \(0\in\mathbb N\).
\end{definition}

\begin{restated}{th:cubic134}
From \(E\) one can compute a polynomial
\(\mathcal C(t,X,V)\in\Z[t,X,V]\) of degree three in
\((X,V)\). Given a computably enumerable relation
\(W\subseteq\Z\times\mathbb N\) and a sparsity bound \(b\),
one can construct an infinite recursive set \(S\) of primes
inert in every \(H_n\), with
\[
 \#\{q\in S:q\le x\}\le b(x),\qquad
 \sum_{q\in S}q^{-\epsilon}<\infty\quad(\epsilon>0).
\]
The full set of zeros in \(B_S^3\) consists of distinct points
\((t,X_{t,j},V_{t,j})\), one for each \((t,j)\in W\).
The last two coordinates are rational and their reduced
denominators are distinct primes \(P_{t,j},R_{t,j}\) in \(S\).
All these primes are pairwise distinct. The point occurs over
\(D\) precisely when both primes belong to \(U_D\).

For each integer \(t\) the affine plane cubic is smooth over
\(\Z\), is rational over \(\Q\), and has infinitely many
rational points integral simultaneously at any prescribed
finite set of primes. At every finite layer the set of
Frobenius classes attained by primes over \(S\) in a given
finite Galois extension is computable.
\end{restated}

For example, at \(t=0\) one choice of parameters gives
\(f=198,\ m=3\cdot198^{32}\). Put \(P=1597\) and
\(A=P+392\cdot198^{32}\). Then
\[
 \frac{A^2-P^2}{P^2\cdot198^{32}}
     =\frac{784}{P}+\frac{392^2\cdot198^{32}}{P^2}
     \equiv1\pmod3 .
\]
This supplies the extra factor of 3 in the congruence
that makes the second coordinate integral at the small
primes. Section~\ref{sec:gausssieve134} checks both
denominators for this example.

The proof uses the progression estimate of Grimmelt
\cite{Grim134} for Fouvry--Iwaniec primes. A determinant
argument following Zhang~\cite{ZRad36} and Pasten
\cite{Pasten36} controls the height when a small part
of the divisor of a difference lies outside the support.
The remaining calculation counts exponent vectors by
testing whether a rational function is a cube over finite
fields. A polynomial on tuples then gives the following
consequence, for a single universal choice of support.
\begin{restated}{th:surface134}
Use the same \(S\) as in Corollary~\ref{cor:univ134}.
Let \(h=1\) or \(2\), \(k\ge1\), and let
\(W_0\subseteq\Z^k\times\Z^h\times\mathbb N\)
be computably enumerable. There is an integer polynomial
in the parameters \(\mathbf e\) and \(h+2\) unknowns
\(\mathbf y,X,V\) such that, for each integer input
\(\mathbf e\), its zeros over \(B_S\) are in bijection with
the pairs \((\mathbf y,j)\) for which
\((\mathbf e,\mathbf y,j)\in W_0\), preserving \(\mathbf y\).
Every such zero is rational. The statement holds simultaneously
in every unital subring containing \(\Z[1/q:q\in S]\).
Each fibre is a smooth geometrically integral rational
hypersurface, with a Zariski dense set of rational points
integral simultaneously at any prescribed finite set of primes.
\end{restated}

For \(h=1\), a program that prints \((0,j)\) for
\(0\le j<3\) at a given input produces exactly three
points on the corresponding surface. All have first
coordinate 0. The other six coordinates have six distinct
prime denominators.

The last two sections enlarge the set of denominator ideals.
The extra ideals can lie over a positive density of rational
primes. For the strongest statement we use a square
\(\beta=\Delta^2\) in the construction of the cubic.
We apply it to \(t=-(5T+1)^2\) and choose the relation
used to build the support with this input map.
In particular the new support need not be the one used
for the example at \(t=0\).
The enlarged rings have the two-witness definitions and
the three- and four-variable counts above, including the
uniqueness assertion for definitions.
\begin{restated}{th:sharpdensity135}
In every finite layer \(H_n\) there is a recursive set of
inverted prime ideals of natural density, by norm,
\[
                             \frac{n-1}{2n}
\]
for which Theorem~\ref{th:fullpartial135} holds and binary
quadratics remain decidable. In particular undecidability
in two variables starts in degree three on these rings.
The construction and the quadratic decision procedure
are uniform in the layer.
\end{restated}

For \(H_8\) each completely split prime congruent to three
modulo four contributes seven inverted ideals of norm
equal to that prime. The splitting and congruence conditions
together have density \(1/16\), giving density \(7/16\)
for the inverted ideals. By keeping one place we prevent
the reciprocal of the rational prime from entering the ring.

\section[Two unknowns in a real tower]{Two unknowns throughout a real cyclotomic tower}
\label{sec:gaussmain134}

Fix a finite set \(E\) of primes containing 2 and 3.
Write \(K\) for the compositum of the real cyclotomic
\(\Z_\ell\)-extensions of \(\Q\) for \(\ell\in E\).
For \(n\) supported on \(E\), the unique layer \(H_n\)
of degree \(n\) is cyclic. Indeed the factors of its Galois
group have pairwise coprime prime power orders. The union of
these layers is \(K\). Including 2 and 3 allows us to treat
any smaller set of directions by restriction.

\begin{definition}\label{def:support134}
For a set \(S\) of rational primes put
\(B_S=\mathcal O_K[1/q:q\in S]\).
A point over a unital subring \(D\subseteq B_S\) has all its
coordinates in \(D\). Put \(U_D=\{q:1/q\in D\}\). Then
\(D\cap\Q=\Z[1/q:q\in U_D]\) by B\'ezout's identity.
A sparsity bound is an unbounded nondecreasing computable
function \(b:\mathbb N\to\mathbb N\). We take \(0\in\mathbb N\).
\end{definition}

\subsection{An integral equation}

Choose an odd prime \(r_0\notin E\) and a prime
\(l\notin E\) congruent to 1 modulo \(r_0\). Choose a
generator \(g\) of \(\F_l^\times\). Write
\[
 s=l-1,\quad D_l(y)=1+y+\cdots+y^s,\qquad
 \Delta=2l\prod_{\ell\in E\setminus\{2\}}\ell^2 .
\]
Take \(\beta\) a positive multiple of \(\Delta\) exceeding
\(l^2\). Put
\begin{equation}\label{eq:forms134}
 \begin{aligned}
 F(t)&=D_l(\beta t), & G(t)&=D_l(-\beta t),\\
 f(t)&=\Delta F(t)^3, & m(t)&=3f(t)^{32}G(t).
 \end{aligned}
\end{equation}
Both signs of \(D_l\) are positive on the real line.
In fact \(D_l(y)\ge\max(1,|y|^s)/2\) there, by the
geometric sum and the reciprocal identity.
Find \(C\in\Z[t]\) satisfying
\begin{equation}\label{eq:crt134}
 C(1+f^{32}+f^2)\equiv1\pmod{3f^{32}},
 \qquad 2Cf^2\equiv1\pmod G,\qquad C(t)<0\quad(t\in\mathbb R).
\end{equation}
The ideal generated by \(F,G\) contains 2 by the two
geometric sum identities. Each prime dividing \(\Delta\)
is a unit modulo \(G\) since \(G\equiv1\) modulo that prime.
Hence \(3f^{32}\) and \(G\) are comaximal. The first
inverse is a finite geometric sum since \(3f^{32}\mid f^{33}\).
After combining the inverses into \(C_0\), use
\(C=C_0-m(1+C_0^2)\), since \(m>1\) everywhere on the real line.

Our equation is
\begin{equation}\label{eq:cubic134}
 r=1+6X,\qquad
 \mathcal C(t,X,V)=\frac{(r^2+f^2)(mV+C)-1}{12}=0 .
\end{equation}
The numerator has coefficients divisible by 12 by
\eqref{eq:crt134}, since \(6\mid f\).
For integer \(t\), projection to \(r\) identifies the generic
fibre over \(\Q\) with the affine line minus \(r^2=-f^2\).
For a prime other than 2 or 3, the derivative in \(V\)
is nonzero at each geometric point where \(m\ne0\).
When \(m=0\), the two possibilities are \(f=0,r^2=1\)
and \(G=0,r^2=f^2\ne0\). In both cases the derivative
\(r(mV+C)\) in \(X\) is nonzero. At 2 and 3 this derivative
is 1. This argument also works with \(t\) variable.

At any place where the variables are integral the equation
forces \(r^2+f^2\) to be a unit. Away from the inverted primes
it imposes
\begin{equation}\label{eq:squares134}
 r^2\equiv1+f^{32}\pmod{3f^{32}},\qquad r^2\equiv f^2\pmod G .
\end{equation}
Conversely these congruences and the unit condition give
integral \(V=((r^2+f^2)^{-1}-C)/m\) there.
For any integer \(t\), choose \(r\equiv1\bmod6\) satisfying
\eqref{eq:squares134}. At 3 take the square root near 1
by Hensel's lemma, at the other primes dividing \(f\) take
1, and modulo \(G\) take \(f\). All give a unit norm at
the primes dividing \(m\). At finitely many other primes
take \(r\equiv0\). The Chinese remainder theorem gives
infinitely many rational points integral at the specified
places.

\subsection{Which primes can be inverted}

Call a prime \(q>\max(5,\beta)\) admissible if
\begin{equation}\label{eq:allowed134}
 \begin{aligned}
 q&\equiv5\pmod8,\qquad q\bmod l\in\{g,g^2\},\\
 q&\equiv1+\ell\ \text{or}\ 1+2\ell\pmod{\ell^2}
             \qquad(2\ne\ell\in E).
 \end{aligned}
\end{equation}
It splits in \(\Q(i)\). Its Frobenius generates every
real layer at 2 since \(v_2(q^{2^j}-1)=j+2\) for
\(j\ge0\). At each odd \(\ell\in E\) one has
\(v_\ell(q^{\ell-1}-1)=1\), giving a generator in every
\(\ell\)-power layer by binomial expansion. Thus \(q\)
is inert in \(H_n\). Since \(r_0\mid\operatorname{ord}_l(q)\)
and \(r_0\nmid n\), there is no primitive \(l\)-th root of
unity in \(\F_{q^n}\). At the unique place over \(q\),
\begin{equation}\label{eq:nozero134}
 |F(t)|_q=|G(t)|_q=\max(1,|t|_q)^s .
\end{equation}
Here \(|q|_q=q^{-1}\). For integral \(t\) this follows
by reduction, and otherwise the leading term dominates.

\begin{lemma}\label{lem:descent134}
For any set \(U\) of admissible primes, every zero of
\eqref{eq:cubic134} over \(B_U\), including its input
coordinate, belongs to \(\Q^3\).
\end{lemma}
\begin{proof}
Work in a finite layer \(H=H_n\) containing the coordinates.
Set \(x=r+if,\ \bar x=r-if,\ z=x/\bar x\).
Both factors are units away from \(U\) in \(H(i)\).
Extend each \(\sigma\in\operatorname{Gal}(H/\Q)\) by fixing
\(i\). It fixes both primes over each \(q\in U\), distinguished
by the image of \(i\). Thus \(\sigma x/x\) and
\(\sigma z/z\) are ordinary units. The latter has absolute
value 1 at every archimedean embedding and is congruent to
1 modulo the full ideal \((3)\), as \(3\mid f\) and
\(r\equiv1\bmod3\). Unless it equals 1, the norm of its
difference from 1 is at least \(3^{2n}\) and at most
\(2^{2n}\). Therefore \(z\in\Q(i)\) and
\(r/f=i(z+1)/(z-1)\in\Q\). In particular
\(u=\sigma f/f=\sigma r/r=\sigma x/x\) is an ordinary
totally positive unit.

Write \(h\) for absolute logarithmic height. All
archimedean values of \(f\) exceed 1. At places over \(U\)
its absolute values are at least 1 by \eqref{eq:nozero134}.
Everywhere else \(f\) is integral. The product formula gives
\[
 h(f)=\frac1n\sum_{\mathfrak p\nmid U}
       \operatorname{ord}_{\mathfrak p}(f)\log N\mathfrak p
       \ \ge\ \log\Delta ,
\]
where the sum runs over finite places outside \(U\).
By \eqref{eq:squares134} applied also to \(\sigma r\),
\(f^{32}\) divides \(u^2-1\) outside \(U\). If this
difference is nonzero then
\(32h(f)\le h(u^2-1)\le4h(f)+\log 2\), a contradiction.
Thus \(u=1\) and \(r,f\) are rational. The real cube
function is injective, so \(F(\sigma t)=F(t)\).
The polynomial \((F(Y)-F(T))/(\beta(Y-T))\) is 1 modulo
2 and both arguments are integral above 2. Hence
\(\sigma t=t\). The two remaining coordinates follow
from the displayed formulas for \(r,V\).
\end{proof}

For fixed ordinary integer input the first paragraph suffices.
In this case the same conclusion for \(X,V\) holds in any
totally real algebraic extension in which each \(q\in U\)
has a unique place in every finite subextension. Indeed compare
two embeddings of a finite subfield in a normal closure,
extending both by fixing \(i\). At a prime over \(q\) their
induced places on the field with \(i\) adjoined agree by
uniqueness and the prescribed image of \(i\). The normalised
valuations agree, so the same unit and norm argument applies.

\section[Gaussian units and their differences]{A height bound for Gaussian units with a partially supported difference}
\label{sec:height134}

Let \(T\) be a finite set of rational primes and let \(S\) consist
of all Gaussian primes above \(T\), with one representative per
associate class. A Gaussian \(T\)-unit is an element of
\(\mathbb Q(\mathrm i)^\times\) with zero order at every Gaussian
prime outside \(S\). Use the ordinary complex modulus at infinity.
For a nonzero Gaussian rational \(u=a/b\) in lowest terms put
\[
 h(u)=\log\max\{|a|,|b|\},\qquad
 M_T(u)=\sum_{\varpi\notin S}
             \max\{0,\operatorname{ord}_{\varpi}u\}\log|\varpi|.
\]
Here and below prime sums use one representative per associate
class. Since \(\log|\varpi|=\tfrac12\log N(\varpi)\), this is
the absolute logarithmic height and the corresponding positive
finite valuation mass outside \(T\).

\begin{lemma}\label{lem:height134}
Suppose \(z\ne1\) is a Gaussian \(T\)-unit and
\[
                         M_T(1-z)\le h(z)/10.
\]
For fixed \(T\) there is a computable upper bound for \(h(z)\).
If \(\#T\) stays bounded and every \(p\in T\) is at most \(X^2\),
then \(h(z)\le X^{o(1)}\) uniformly as \(X\to\infty\).
\end{lemma}

The proof adapts Zhang's finite-difference interpolation
\cite{ZRad36} and Pasten's weighted evaluation set, determinant
and congruence corrections
\cite[Lemmas 2.1, 3.1 and \S5]{Pasten36}.
A bound on the radical of the full triple would count all the
primes in \(M_T(1-z)\). Their total logarithmic weight can be
a fixed proportion of the height. Instead we extract a high
power of a single Gaussian prime from the part over \(T\).
We give the details of the determinant argument for this modulus.

\begin{proof}
Write \(H=h(z)\), and let \(s\ge1\) bound \(\#S\), so one may
take \(s=\max(1,2\#T)\) for a single set. The case \(H=0\)
is immediate. Factor
\[
             z=\zeta\prod_{\ell=1}^r \alpha_\ell^{a_\ell},
 \qquad \zeta^4=1,\quad \alpha_\ell\in S,
\]
where the primes are distinct and all exponents are nonzero.
Thus \(1\le r\le s\) and
\[
 H\le\sum_\ell |a_\ell|\log|\alpha_\ell|\le 2H.
\]
By computing \(h(1/(1-z))\) we get
\begin{equation}\label{eq:mass134}
 h(1-z)=M_T(1-z)+\log^+|1-z|^{-1}
    +\sum_{\varpi\in S}\max\{0,\operatorname{ord}_{\varpi}(1-z)\}
                                      \log|\varpi|,
\end{equation}
where \(\log^+ x=\max(0,\log x)\). Also
\(|h(1-z)-H|\le\log2\).

\paragraph{Logarithmic forms.}
Apply Gy\H ory and Yu \cite[Propositions 4 and 6]{GY133}
to \(\Lambda=z-1\) with the \(r\) prime bases and the last
base \(\zeta\) of exponent one, allowing \(\zeta=1\).
This gives at least two bases, and \(\Lambda\ne0\).
For the complex estimate in their Proposition 4 take the
height parameters \(\max(2h(\alpha_\ell),\pi)\) and \(\pi\)
for the last base. All are \(O(1+H)\) and the exponents
are \(O(1+H)\). Thus their parameter \(B\) can be taken
as an effective constant depending on \(s\) times \((2+H)^2\),
satisfying their condition (21). We obtain
\begin{equation}\label{eq:arch134}
 \log^+|1-z|^{-1}\ll_s
       \log(2+H)\prod_{\ell=1}^r (1+\log|\alpha_\ell|).
\end{equation}
For each finite place in \(S\), the last exponent one
has minimal \(p\)-adic order, as required in their Proposition 6.
Take \(B_n=1\), \(B\ge2\) the larger of two and the maximum
absolute exponent, and \(\delta=1/B\). In its maximum the term
involving \(\delta B/B_n\) is bounded, and the logarithm
in the other term is \(O_T(\log(2+H))\), since all bases
come from a fixed finite list. This bounds each positive order
in \eqref{eq:mass134} by \(O_T(\log(2+H))\), effectively.
It follows that
\[
            9H/10\le\log2+C_T\log(2+H)
\]
with computable \(C_T\). The right side has derivative
less than \(1/2\) once \(H>2C_T\), so a computable cutoff
follows by doubling.

\paragraph{One prime for a varying set.}
Suppose now that \(0<\epsilon\le1\) and along a sequence
\(X\to\infty\) we have \(H\ge X^\epsilon\).
Set \(W=\log X\). Each prime in \(S\) has modulus at most
\(X^2\), including the inert primes. Hence
\eqref{eq:arch134} is \(O_s((1+W)^s\log(2+H))=o(H)\).
By \eqref{eq:mass134}, for large \(X\) some \(\varpi\in S\)
satisfies
\[
           \operatorname{ord}_{\varpi}(1-z)\log|\varpi|
                              \ge H/(2s).
\]
In particular \(\varpi\) is not among the \(\alpha_\ell\).
Define
\[
 k=\left\lceil W/\log|\varpi|\right\rceil,\quad
 Q=\varpi^k,\quad L=\log|Q|,\quad
 D_0=\left\lfloor H/(6sW)\right\rfloor .
\]
Then \(W\le L\le3W\) and \(z\equiv1\bmod Q^{D_0}\).
Congruences of Gaussian rationals here use the localisation
at \((\varpi)\). Remove the torsion by writing
\[
 Z=z^4=\alpha^e,\qquad e_\ell=4a_\ell,\qquad A=\max_\ell|e_\ell|.
\]
We have \(Z\ne1\) since \(H>0\), and \(Z\equiv1\bmod Q^{D_0}\).
Also
\begin{equation}\label{eq:size134}
 H/W\ll_s A\ll H,\qquad
 \sum_\ell |e_\ell|\log|\alpha_\ell|\le8H,\qquad
 \sum_\ell\log|\alpha_\ell|\le2sW .
\end{equation}

\paragraph{Congruences for nearby exponents.}
Fix an integer \(m\ge3\), to be chosen in terms of \(s,\epsilon\)
at the end. Put
\[
 G=\min\{(\log A)/8,L/2\},\qquad t=L-G .
\]
For all sufficiently large \(X\), \eqref{eq:size134} gives
\(G\ge\epsilon W/16\). For \(1\le j<\sqrt A\) round \(je/A\)
coordinatewise to an integral vector \(b(j)\).
Partition the error vectors \(b(j)-je/A\) into \(O_{s,m}(1)\)
boxes of side at most \(1/m\).

Use all \(\rho\in\mathbb Z[\mathrm i]\) prime to \(\varpi\)
with \(|\rho|\le\exp(t)\). There are \(\gg\exp(2t)\) choices
uniformly in \(\varpi\). Indeed a disc of radius \(R\)
contains \(\pi R^2+O(R+1)\) Gaussian integers by comparison
with unit squares, and the multiples of \(\varpi\) are counted
with radius \(R/|\varpi|\), where \(|\varpi|^2\ge2\).
Here \(t\ge W/2\). For fixed \(j\) the residues
\(\rho\alpha^{b(j)}\bmod Q\) are distinct because
\(2\exp(t)<|Q|\) for large \(X\) and each base is a unit.
Group the pairs \((j,\rho)\) by the error box and this residue.
There are \(|Q|^2\) possible residue classes, so one group
has a set \(J\) of distinct indices with
\[
             N:=\#J\gg_{s,m}\sqrt A\exp(-2G)
                        \gg A^{1/4},
\]
since \(G\le(\log A)/8\).
Write \(\rho(j)\) for the correction in the group at \(j\).

\paragraph{Choice of the interpolation prime.}
We claim that for some rational prime
\(D_0/4<q\le D_0\), the classes \(qj/A\) with \(j\in J\)
meet every open arc of radius \(\xi=1/(4m)\) modulo one.
For each positive integer \(h_0\) write
\(S_{h_0}(u)=\sum_{j\in J}\exp(2\pi\mathrm i h_0uj/A)\).
Orthogonality over periods of length \(A\) gives
\[
        \sum_{u=1}^{D_0}|S_{h_0}(u)|^2
                   \le(A+D_0)h_0 N.
\]
Indeed each \(j\) has at most \(\gcd(h_0,A)\) matches
modulo \(A\) after multiplication by \(h_0\).
Fix an integer \(R>1/\xi^2\). Outside
\(O_m((A+D_0)/N)\) exceptions all the sums with
\(1\le h_0<R\) have modulus less than \(N/(4R)\).
For each such \(u\), expanding the square shows that for
every real \(\theta\)
\[
 \frac1N\sum_{j\in J}\frac1R
   \left|\sum_{h_0=0}^{R-1}
       \exp\big(2\pi\mathrm i h_0(uj/A-\theta)\big)\right|^2
       >\frac12 .
\]
The constant term is one and the total contribution of the
remaining terms has modulus at most \((R-1)/(4R)\).
Outside the arc about \(\theta\) each normalised square
is at most \(1/(4R\xi^2)\) by the geometric sum formula.
Thus each arc is met. Since \(A/D_0\ll_s W\),
\(W\ll_\epsilon\log A\) and \(\log D_0=O_s(\log A)\),
the number of exceptions is \(o(D_0/\log D_0)\).
The prime number theorem supplies \(q\) as claimed.

Fix \(j_*\in J\). For \(0\le i<m\) choose \(j_i\in J\)
with \(q(j_i-j_*)/A\) within \(\xi\) of \(i/m\) modulo one.
Writing \(\lambda_i=(j_i-j_*)/A\), we have integers \(v_i\)
with
\begin{equation}\label{eq:slopes134}
 v_i\equiv i\pmod m,\qquad
 |\lambda_i-v_i/(mq)|\le1/(4mq),\qquad |v_i|\le mq/2,
\end{equation}
where the last assertion follows for large \(X\) from
\(|\lambda_i|\le A^{-1/2}\).
Put \(w_i=\alpha^{b(j_i)-b(j_*)}\),
\(\rho_i=\rho(j_i)\) and \(\rho_*=\rho(j_*)\). We have
\begin{equation}\label{eq:corrections134}
 Z\equiv1\bmod Q^q,\qquad
             \rho_i w_i\equiv\rho_*\bmod Q .
\end{equation}
All entries in these congruences are units at \((\varpi)\).

\paragraph{Weighted evaluation.}
Set \(D=(m+1)q\), \(B=(m+2)q\). Multi-indices are
nonnegative and \(|y|=\sum_{i=0}^{m-1} y_i\).
For
\[
 V=\{(x,y)\in\mathbb Z\times\mathbb Z_{\ge0}^m:
               |y|\le B,\quad 0\le mqx+v\cdot y<B\}
\]
evaluation is injective on polynomials in \(x,y\) of weight
less than \(D\), with weights \(q,1,\ldots,1\).
It suffices to prove this over \(\mathbb Q\), since the
evaluation matrix has rational entries.

Suppose a nonzero rational polynomial \(P\) of this weight
vanishes on \(V\). On the larger set \(y\ge0,\ mqx+v\cdot y\ge0\)
the values have bounded denominators and some value is nonzero,
by varying \(x\) and then the \(y_i\). Scale \(P\) so that
these values are integral and at least one is prime to \(q\).
Define a nonzero linear functional on
\(\mathbb F_q[U,T_0,\ldots,T_{m-1}]\) by sending \(U^j T^y\)
to zero unless \(j\equiv v\cdot y\bmod mq\), in which case
its value is \(P((j-v\cdot y)/(mq),y)\bmod q\).

Choose integers \(a'_i\ge0\) congruent to \(v_i\bmod mq\).
In this polynomial ring consider the ideal
\[
 I=(U^m-1,\ U^{a'_i}T_i-1\ (0\le i<m)).
\]
In products of \(B\) generators, group copies of \(U^m-1\)
into blocks of \(q\) to obtain \(U^{mq}-1\) in characteristic
\(q\). Expand any remaining fewer than \(q\) copies first.
Against any monomial the block gives a first difference in
\(x\), while \(U^{a'_i}T_i-1\) gives a first difference
shifting \(y_i\) by one and \(x\) by \((a'_i-v_i)/(mq)\).
Both shifts preserve the support congruence. On that support
these differences lower the weight by at least \(q\) and one,
respectively, before reduction modulo \(q\).
The total weight decrease is at least \(B-(q-1)>D\).
Hence the functional kills \(I^B\).

The ideal also has generators \(T_0-1\) and
\(UT_i-T_{i-1}\), with indices modulo \(m\).
Indeed both lists impose \(U^m=1\) and \(T_i=U^{m-i}\),
using \(a'_i\equiv i\bmod m\), and follow from these relations.
Thus the \(T_i\) span the quotient by \(I\) as a vector space.
Reducing the coefficients of products of the latter generators
successively modulo \(I\) shows that modulo \(I^B\) it suffices
to take one \(T_i\) times fewer than \(B\) such generators.
All monomials in these products have \(j<B,\ |y|\le B\).
Every one satisfying the support congruence corresponds to a
point of \(V\). This would make the functional zero, a contradiction.

\paragraph{A Gaussian determinant.}
Let \(\mathcal V=V\cup(V+(1,0))\) and put
\(n=x+\lceil B/2\rceil\). By \eqref{eq:slopes134},
\(0\le n=O(D)\) on \(\mathcal V\). Multiply
\((Z^n w^y)_{(x,y)\in\mathcal V}\) by a common scalar
\(\gamma\) to form a primitive Gaussian integral vector
\(b_{x,y}=\gamma Z^n w^y\). This is possible by unique
factorisation, and \(\gamma\) is a unit at \((\varpi)\)
because all the original entries are units there.
Write \(h_*=\log\max_{\mathcal V}|b_{x,y}|\).
We prove
\begin{equation}\label{eq:det134}
            \frac{L-t}{2}\le \frac{h_*}{D}
                              +\frac{t}{m+1}+O_m(1).
\end{equation}

With columns indexed by \(\mathcal V\), take two families
of Gaussian integral rows
\[
 \begin{aligned}
 A_{a,\nu}(x,y)&=\binom na\binom y\nu
                           &&(qa+|\nu|<D),\\
 B_\beta(x,y)&=b_{x,y}\binom y\beta
                  \rho_*^{B-|y|}\rho^{y-\beta}
                           &&(|\beta|<D/2).
 \end{aligned}
\]
Multi-index binomials and powers denote products, and the
second entry is zero unless \(y\ge\beta\) coordinatewise.
Write \(f_i=\rho_iw_i/\rho_*\). A linear relation over
\(\mathbb Q(\mathrm i)\) would give
\[
             P(x,y)+Z^n f^y P_1(y)=0
                       \qquad ((x,y)\in\mathcal V),
\]
where \(P\) has weight less than \(D\) and \(P_1\) has
degree less than \(D/2\). Evaluating at \((x+1,y)\)
and subtracting \(Z\) times the relation at \((x,y)\)
gives \(P(x+1,y)-ZP(x,y)=0\) on \(V\), hence identically.
Its top weighted part would be \((1-Z)\) times that of
\(P\), forcing \(P=0\). Injectivity then gives \(P_1=0\).
Since the respective binomial polynomials are independent
and the scalar factors in each row are nonzero, the rows
are independent.

Take a nonzero square minor using all rows. Extend the
notation \(A_{a,\nu}\) to all weights. By the binomial theorem
the row \(B_\beta\) equals
\[
 \gamma\rho_*^{B-|\beta|}w^\beta
      \sum_{\substack{a\ge0\\ \nu\ge\beta}}
       \binom{\nu}{\beta}(Z-1)^a(f-1)^{\nu-\beta} A_{a,\nu}.
\]
Indeed expand \(Z^n\) and \(f^{y-\beta}\), and use
\(\binom y\beta\binom{y-\beta}{\nu-\beta}
=\binom y\nu\binom\nu\beta\).
Only finitely many terms survive on the column set.
Subtract all terms of weight less than \(D\) using rows
of the first family. The coefficients are integral at
\((\varpi)\), and by \eqref{eq:corrections134} the remaining
terms are divisible there by \(Q^{D-|\beta|}\).
Consequently the original Gaussian integer determinant
is divisible by \(Q^{\sum_\beta(D-|\beta|)}\).
Its logarithmic modulus is at least
\(L\sum_\beta(D-|\beta|)\).

The number \(N_1\) of second rows is \(\asymp_m D^m\) and
there are \(O_m(D^m)\) first rows, since \(a\le m\) there.
The first entries have modulus at most \(\exp(O(D))\).
Each second entry is at most
\(2^B\exp(h_*+(B-|\beta|)t)\) in modulus. The logarithm
of the factorial of the matrix size is \(O_m(N_1\log D)\).
The determinant expansion therefore yields
\[
 (L-t)\sum_\beta(D-|\beta|)
      \le N_1(h_*+qt)+O_m(DN_1),
\]
since \(B-D=q\). Each summand on the left before multiplication
by \(L-t\) is at least \(D/2\), proving \eqref{eq:det134}.

\paragraph{Comparison of heights.}
On \(\mathcal V\), the range of \(x+\lambda\cdot y\) has
length at most \(1+B/(mq)+B/(2mq)\le4\). This follows by
using \(0\le x+v\cdot y/(mq)< B/(mq)\) on \(V\),
\eqref{eq:slopes134} and the unit translate.
Replacing \(n\) by \(x\) in the vector multiplies all
entries by the same scalar and leaves \(h_*\) unchanged.
The exponent of \(\alpha_\ell\) in \(Z^x w^y\) equals
\[
 e_\ell(x+\lambda\cdot y)
   +\sum_{i=0}^{m-1} y_i
       \big(b_\ell(j_i)-b_\ell(j_*)-\lambda_i e_\ell\big).
\]
Each parenthesis has modulus at most \(1/m\), by the common
error box. Thus the exponent has range of length at most
\(4|e_\ell|+2B/m\). Subtracting the minimum exponent
of each prime gives primitive Gaussian integral coordinates,
unique up to a common Gaussian unit. By \eqref{eq:size134},
\[
 h_*\le \sum_\ell(4|e_\ell|+2B/m)\log|\alpha_\ell|
                               \le32H+4sBW/m .
\]
For large \(X\), \(q>D_0/4\) gives \(H/q\le48sW\).
Using \(B/D\le2\) and \(t\le3W\) in \eqref{eq:det134}
now yields
\[
       \epsilon W/32\le G/2
          \le (1544s+3)W/m+O_m(1).
\]
Choose \(m>64(1544s+3)/\epsilon\) first and then let
\(X\) grow along the sequence. This is impossible, proving
the uniform estimate.
\end{proof}

\section[Adjoining two primes]{Adjoining two primes for one prescribed point}
\label{sec:gausspairs134}

We first bound the number of exponent patterns that can occur
when the primes vary. Throughout this section \(T\) denotes a
finite set of admissible primes. By Lemma~\ref{lem:descent134}
all the points under consideration are rational.

\begin{lemma}\label{lem:list134}
The zeros over \(B_T\) form a computable finite list, even
with \(t\) variable. For bounded \(\#T\) and \(\max T\le Y^2\)
their coordinates, as well as \(x,\bar x,z\) of the descent,
have logarithmic heights at most \(Y^{o(1)}\).
There are no zeros for \(T=\varnothing\).
\end{lemma}
\begin{proof}
For \(t=n/a\) in lowest terms, \(a>0\), write
\[
 F_t=a^s F(t),\qquad G_t=a^sG(t),\qquad f_t=\Delta F_t^3 .
\]
These positive integers are coprime to every admissible prime.
At a prime dividing \(a\) this uses the leading term, and at
the rest it follows from \eqref{eq:nozero134}.
Moreover \(F_t,G_t\) are coprime to each other and to
\(\Delta\) when \(a\) is supported on admissible primes, by
the geometric sum identities. In particular
\[
 M=h(f(t))=\log f_t,\qquad
 F_t\ge\tfrac12\max(a^s,|\beta n|^s).
\]
Indeed \(f(t)>1\) and the fraction \(f_t/a^{3s}\) is reduced.
The first congruence in \eqref{eq:squares134} excludes
\(r^2=1\) at 3. Since \(f_t^{32}\) divides the numerator
of \(r^2-1\), we have
\[
 32M\le 2h(r)+\log 2,\qquad h(r)\le M+h(z)+\log 2.
\]
For the second estimate use \(r=if(z+1)/(z-1)\) and the
two linear forms in a primitive numerator and denominator.
Now \(M_T(1-z)=M+\log2\), since \(1-z=-2if/\bar x\)
and \(\bar x\) is a Gaussian \(T\)-unit. Thus
\(10M_T(1-z)\le h(z)\) since \(M\ge\log\Delta\).
Apply Lemma~\ref{lem:height134}. The remaining heights follow
by the displayed inequalities and the fixed rational formulas.
The fixed-set bounds give finite enumeration by numerators
and denominators. For the empty set \(z\) would be a Gaussian
unit of height zero.
\end{proof}

\subsection{Separating inputs of equal homogeneous value}

Fix the requested input \(t\in\Z\), and abbreviate
\(f=f(t)=f_t\). Form the finite list of all reduced \(t'=n/a\)
with \(a\) supported on admissible primes and \(F_{t'}=F_t\).
It is computable by the lower bound in Lemma~\ref{lem:list134}.
Let \(\mathcal D\) be the primes dividing any \(G_{t'}\) on
the list. All are outside the admissible set and prime to
\(2\Delta F_t\).

\begin{lemma}\label{lem:separate134}
If \(t'\) is on the list and \(G_{t'}\mid G_t\), then \(t'=t\).
\end{lemma}
\begin{proof}
Write \(J(y)=D_l(-y)/D_l(y)\). On \(y>1\) the reciprocal
of \(J\) is strictly decreasing. Its logarithmic derivative is
\[
 \frac{2l y^{l-1}}{y^{2l}-1}-\frac2{y^2-1}<0
\]
by the strict arithmetic-geometric mean inequality for
\(1,y^2,\ldots,y^{2s}\). Also \(J(1)=1/l\),
\(J(0)=1,\ J(1/y)=J(y)\) for \(y\ne0\), and \(J(-y)=1/J(y)\).
Consequently
\[
 0<G_t/G_{t'}=J(\beta t)/J(\beta t')\le l^2.
\]
The integer on the left is 1 modulo \(\beta\), since
\(G_{t'}\equiv F_{t'}=F_t\equiv G_t\equiv1\pmod\beta\).
It must be 1. Monotonicity and the identities for \(J\)
give \(t'=t\) or \(\beta^2tt'=1\). The second equality is
impossible at 2.
\end{proof}

\subsection{Producing the two denominators}

\begin{lemma}\label{lem:pair134}
For all sufficiently large \(Y\) there are
\(\gg_t Y^2/(\log Y)^2\) choices of a prime \(P\) and
an integer \(A\) with
\[
 P,|A|>Y^{2/3},\qquad R=A^2+f^2P^2\le Y^2
\]
such that \(P,R\) are distinct admissible primes,
\(r=A/P\equiv1\bmod 6\), and
\begin{equation}\label{eq:exact134}
 r^2\equiv1+f^{32}\pmod{3f^{32}},\qquad
 v_q(r^2-f^2)=v_q(G_t)\quad(q\in\mathcal D).
\end{equation}
Each gives a point with denominators \(P,R\) in that order.
\end{lemma}
\begin{proof}
Use the fixed modulus
\(L=3f^{32}\prod_{q\in\mathcal D} q^{1+v_q(G_t)}\).
Choose a unit \(p_0\bmod L\) satisfying
\eqref{eq:allowed134} with the alternatives \(g,1+\ell\).
Choose \(A_0\) so that
\(A_0^2\equiv p_0^2(1+f^{32})\bmod 3f^{32}\), using the
same roots as for the local points. At a prime of
\(\mathcal D\) with \(e=v_q(G_t)>0\), use
\(A_0=fp_0+q^e\bmod q^{e+1}\). At the remaining primes
of \(\mathcal D\) use \(A_0=0\bmod q\).
Then \(v=A_0^2+f^2p_0^2\) is a unit modulo \(L\). At
primes dividing \(G_t\) its reduction is \(2f^2p_0^2\).
Since \(v_2(f)=1\), it is 5 modulo 8. At the other
specified tower primes it is \(1+2\ell\bmod\ell^2\),
and it is \(g^2\bmod l\). For \(P\equiv p_0\bmod L\)
and \(R\equiv v\bmod L\), we get \(A^2\equiv A_0^2\bmod L\).
This suffices for all the conditions on the square.
Choose the sign of \(A\) to give \(A/P\equiv1\bmod3\).
Parity already holds.

For clarity we detail the prime theorem used here.
Apply Grimmelt's progression theorem
\cite[Theorem 1.3]{Grim134} with
\(\omega(h)=1\) if \(h=fP\) with \(P\) prime in the
class \(p_0\bmod L\), and zero otherwise. This is a bounded
weight. The von Mangoldt sum over \(k^2+h^2\le Y^2\)
in the class \(v\bmod L\), weighted by \(\omega(h)\),
has main term
\[
 \frac1{\varphi(L)}
 \sum_{k^2+h^2\le Y^2}\omega(h)
       \rho_h(L,v)\prod_{p\nmid hL}
          \left(1-\frac{\chi_4(p)}{p-1}\right)
\]
and error \(O_{L}(Y^2/(\log Y)^4)\). Here \(\chi_4\) is
the nonprincipal character modulo 4 and \(\rho_h(L,v)\)
counts roots of \(k^2+h^2\equiv v\bmod L\).
On the support of \(\omega\) it is at least one. The
product is bounded below by a positive constant depending
on \(L\), since only the prime \(P\) can be removed from
the fixed product over \(p\nmid L\), which converges to a
positive number by the prime number theorem in progressions.
Restricting to \(Y/4\le h\le Y/2\) in the main term gives
\(\gg_L Y^2/\log Y\) by that theorem.

Proper prime powers contribute \(O(Y^{1+o(1)})\), by
the divisor bound for sums of two squares. The contribution
of \(P\) or \(|k|\) at most \(Y^{2/3}\) is
\(O(Y^{5/3}\log Y)\). Dividing by \(2\log Y\) and allowing
bounded multiplicity for signs proves the count.
The norm \(r^2+f^2=R/P^2\) is a unit after the two inversions.
The congruences make \(V\) integral at primes of \(m\).
Since \(P\nmid A\) and \(P,R\) are prime to \(6m\),
\[
 X=(A-P)/(6P),\qquad V=(P^2/R-C)/m
\]
have precisely the asserted denominators.
\end{proof}

\section[Excluding further points]{Excluding further points by reduction modulo split primes}
\label{sec:gausssieve134}

Fix the old set \(T\) and the integer request \(t\).
For each pair of Lemma~\ref{lem:pair134} put
\[
 P=a_1^2+a_2^2,\quad \rho=a_1+ia_2,\quad
 \pi=A+ifP,\quad R=\pi\bar\pi .
\]
Use one representation of \(P\). All the candidates lie in
the box \(|a_1|,|a_2|\le\sqrt Y,\ |A|\le Y\). We count
bad choices in this whole box. Throughout the argument \(T,t\)
are fixed while \(Y\) grows.

\begin{proposition}\label{prop:exclude134}
For all but \(o(Y^2/(\log Y)^2)\) candidates, passing
from \(B_T\) to \(B_{T\cup\{P,R\}}\) adds precisely the
point of Lemma~\ref{lem:pair134}.
\end{proposition}
\begin{proof}
We may assume that both primes exceed every member of \(T\).
For any point over the larger ring use primes on letters
to denote the corresponding \(t',r',x',z'\).
By Gaussian factorisation and \(z'\bar z'=1\), it has
\begin{equation}\label{eq:exp134}
 \begin{aligned}
 z'&=c(\rho/\bar\rho)^u(\pi/\bar\pi)^v,\\
 \bar x'&=d\rho^{j_1}\bar\rho^{j_2}\pi^{j_3}\bar\pi^{j_4},\\
 \frac{\bar x'(z'-1)}{2i\Delta}&=F(t')^3 ,
 \end{aligned}
\end{equation}
with \(c,d\) Gaussian \(T\)-units. By Lemma~\ref{lem:list134}
all exponents, including those of \(c,d\) at the old primes,
have absolute value \(\le Y^{o(1)}\). Indeed the reduced
numerator and denominator have logarithmic modulus at most
the height. The number of choices of these integers and
Gaussian unit factors is \(Y^{o(1)}\) since their number of
coordinates is fixed. This bound concerns the list of exponent
vectors over the whole box. In particular \(c,d\) can be fixed
before a choice of the new primes.

\paragraph{A simple zero.}
Fix one vector with \((u,v)\ne(0,0)\), excluding for now
\(u=0,\ |v|=1,\ c=1\). Use primes
\[
       Y^{1/10}\le p\le2Y^{1/10},\qquad p\equiv1\bmod12 .
\]
Choose either reduction of \(i\) in \(\F_p\). Discard primes
dividing \(2f\Delta\), old primes, and, if \(c\ne1\), primes
at which \(c-1\) can reduce to zero. The last exclusion costs
\(Y^{o(1)}\) primes by the height bound. Nonzero exponents
\(u,v\) have absolute value less than \(p\) for large \(Y\).
There remain \(J\gg Y^{1/10}/\log Y\) primes.

Off the zero sets of \(\rho,\bar\rho,\pi,\bar\pi\), use the
independent coordinates
\[
 \rho,\quad \bar\rho,\quad H=\pi/\bar\pi,\qquad
 A=if\rho\bar\rho\,(H+1)/(H-1).
\]
The two linear forms in \(a_1,a_2\) are independent, and
\(H\ne0,1\). Thus \(\bar x'\) in \eqref{eq:exp134}
is an invertible regular function on this open set.
If \(u\ne0\), fix \(\bar\rho,H\) and vary \(\rho\).
The function \(z'-1\) has simple zeros over the algebraic
closure away from 0 and infinity. If \(u=0\), fix
\(\rho,\bar\rho\) and vary \(H\). Then \(cH^v-1\)
has a simple zero away from \(0,1,\infty\) because of the
exceptions already removed. In either case
\[
                     W^3=\bar x'(z'-1)/(2i\Delta)
\]
defines a geometrically integral cover of the variable line.
Indeed a simple zero precludes a cube over the algebraic
closure. Its smooth projective model has genus \(Y^{o(1)}\)
by Riemann--Hurwitz, since only zeros and poles can ramify
and the degrees are \(Y^{o(1)}\).

On this line there are at most \(p+1+Y^{o(1)}\sqrt p\)
points on the model by Hasse--Weil. Each nonzero cubic
residue of the right side contributes three points. Including
the \(Y^{o(1)}\) exceptional arguments gives at most
\((1/3+o(1))p\) possible arguments. Summing over the other
coordinates and restoring \(O(p^2)\) excluded residues yields
a set \(\Omega_p\subseteq\F_p^3\) of size at most \(p^3/2\)
for large \(Y\). Every actual solution for the vector lies
in it modulo \(p\). Indeed \(p\) is neither \(P\) nor \(R\),
and \(F(t')\) is integral there.

\paragraph{A box estimate.}
Let \(I_p\) be the periodic indicator of \(\Omega_p\)
minus its mean. At each surviving lattice point the sum of
the \(I_p\) is at least \(J/2\). For distinct \(p,p'\)
the product has mean zero over a full box of period \(pp'\)
by the Chinese remainder theorem. The incomplete part has
\(O(Y^{3/2}pp')\) lattice points by cutting each side into
intervals of length \(pp'\). Thus the sum of squares over
our box is
\[
       O\big(Y^2J+Y^{3/2+1/5}J^2\big).
\]
Dividing by \(J^2/4\) and summing over the exponent vectors
gives \(O(Y^{19/10+o(1)})\) candidates, negligible for
Lemma~\ref{lem:pair134}.

\paragraph{A quotient supported on the old primes.}
If \(u=v=0\), then \(z'=c\ne1\). Discard pairs where
\(P\) or \(R\) divides the numerator norm of any such \(1-c\).
The union of those prime divisors has size \(Y^{o(1)}\).
For each fixed \(P\) there are \(O(Y)\) choices of \(A\),
and for fixed prime \(R\) at most eight representations as
a sum of two squares. Hence the loss is negligible.
Now \(M_T(1-c)=M_{T\cup\{P,R\}}(1-c)\le h(c)/10\).
The fixed-set assertion of Lemma~\ref{lem:height134}
bounds \(h(c)\) independently of \(Y\). The inequalities
in Lemma~\ref{lem:list134} bound all three coordinates
independently of \(Y\) as well. For sufficiently large \(Y\)
neither new prime occurs in their denominators. Such points
are old.

\paragraph{The two remaining quotients.}
For \(u=0,\ |v|=1,\ c=1\), the formula for \(r'/f(t')\)
gives
\[
           r'/f(t')=\pm A/(Pf).
\]
It follows that the ratio \(f(t')/f\) is a rational
\(T\cup\{P,R\}\)-unit. Indeed \(x'\) equals this ratio
times \(x\) or \(-\bar x\), where \(x=\pi/P\).
The two positive homogeneous numerators \(F_{t'},F_t\)
are coprime to every admissible prime, so \(F_{t'}=F_t\).
Also \(F(t'),F(t)\equiv1\bmod3\), and
\(r',A/P\equiv1\bmod3\), so the sign is positive.
At \(q\mid G_{t'}\) the ratio \(f(t')/f\) is a unit.
The second congruence in \eqref{eq:squares134} and the
exact valuation in \eqref{eq:exact134} imply
\(v_q(G_{t'})\le v_q(G_t)\). Lemma~\ref{lem:separate134}
now gives \(t'=t\). Hence \(r'=A/P\) and the equation
determines \(V'\) uniquely. This proves the proposition.
\end{proof}

\begin{lemma}\label{lem:spare134}
Let \(L_0/\Q\) be finite Galois, and fix a conjugacy class
compatible with one of the admissible residue classes. There
are arbitrarily large admissible primes \(P\) in this class
whose inversion adds no point over \(B_T\).
\end{lemma}
\begin{proof}
Compatibility means that the two restrictions are achieved
by one element of the Galois group of the compositum with
the cyclotomic field of modulus \(8l\prod_{2\ne\ell\in E}\ell^2\).
Chebotarev supplies \(\gg Y/\log Y\) primes in
\([Y/2,Y]\). Write \(P=\rho\bar\rho\).
Use \eqref{eq:exp134} without the factors \(\pi,\bar\pi\).
For \(u\ne0\) the line in \(\rho\) always has a simple zero.
There are at most \(p^2/2\) admissible residues in the
two-dimensional box modulo each auxiliary prime.
The same second moment is \(O(YJ+Y^{1/2+1/5}J^2)\),
so \(O(Y^{9/10+o(1)})\) choices are lost.
For \(u=0\) the old quotient argument discards
\(Y^{o(1)}\) primes and then gives only old points.
\end{proof}

\begin{theorem}\label{th:cubic134}
From \(E\) one can compute a polynomial
\(\mathcal C(t,X,V)\in\Z[t,X,V]\) of degree three in
\((X,V)\). Given a computably enumerable relation
\(W\subseteq\Z\times\mathbb N\) and a sparsity bound \(b\),
one can construct an infinite recursive set \(S\) of primes
inert in every \(H_n\), with
\[
 \#\{q\in S:q\le x\}\le b(x),\qquad
 \sum_{q\in S}q^{-\epsilon}<\infty\quad(\epsilon>0).
\]
The full set of zeros in \(B_S^3\) consists of distinct points
\((t,X_{t,j},V_{t,j})\), one for each \((t,j)\in W\).
The last two coordinates are rational and their reduced
denominators are distinct primes \(P_{t,j},R_{t,j}\) in \(S\).
All these primes are pairwise distinct. The point occurs over
\(D\) precisely when both primes belong to \(U_D\).

For each integer \(t\) the affine plane cubic is smooth over
\(\Z\), is rational over \(\Q\), and has infinitely many
rational points integral simultaneously at any prescribed
finite set of primes. At every finite layer the set of
Frobenius classes attained by primes over \(S\) in a given
finite Galois extension is computable.
\end{theorem}

\begin{proof}
Enumerate \(W\) without repetitions, processing at most one
new pair per stage. Interleave an enumeration of finite Galois
extensions of \(\Q\) and compatible classes as in
Lemma~\ref{lem:spare134}. These data can be enumerated using
splitting fields over \(\Q\) and finite group computations,
with trivial requests included repeatedly. Require all new
primes to exceed every preceding prime and the stage number.
For the primes entering as the \(k\)-th and possibly the
\((k+1)\)-st elements in increasing order, require each to
exceed \(2^{k+1}\) and to satisfy \(b(q)\ge k+1\).
This is possible since the bound is nondecreasing and
unbounded.

For a request in \(W\), search the integer pairs in
Lemma~\ref{lem:pair134} in expanding boxes, checking the
complete lists before and after the inversions by
Lemma~\ref{lem:list134}. Require the difference to be exactly
the designated point. Proposition~\ref{prop:exclude134}
ensures termination. For a class request, similarly check
that the difference is empty, using Lemma~\ref{lem:spare134}.
These algorithms need no effective threshold in the
asymptotic prime counts or the varying-set estimate.
The empty set begins with no points. Every final point uses
only finitely many denominators, so finite induction gives
the assertion over \(B_S\). Definition~\ref{def:support134}
gives the assertion for \(D\). The growing cutoff makes \(S\)
recursive, and the two sparsity estimates follow directly.

Finally let \(L/H_n\) be finite Galois, and let \(N/\Q\)
be a Galois closure containing \(L\). Treat all rational
primes ramified in \(N\) or in the auxiliary cyclotomic
field separately by direct membership and ideal arithmetic.
For every compatible class of \(\operatorname{Gal}(N/\Q)\)
an unramified prime of \(S\) occurs, and only compatible
classes occur outside the exceptional set. For a representative
\(\tau\) the Frobenius over \(H_n\) is the restriction of
\(\tau^n\) to \(L\), since the residue degree is \(n\).
In fact \(\Gamma=\operatorname{Gal}(N/\Q)\) is the product
of \(\operatorname{Gal}(N/H_n)\) and \(\langle\tau\rangle\)
as a set. Thus conjugating \(\tau\) in \(\Gamma\) amounts
to conjugating it by an element fixing \(H_n\). This gives
one well-defined relative class. This completes the algorithm.
\end{proof}

Thus an integer input can have a single witness with two
specified prime denominators, or any prescribed enumerable
list of witnesses. The assertion on \(B_S^3\) also controls
inputs in the tower. The two primes for a point are outputs
of the construction. There is no claim that they may be
prescribed in advance.

\subsection{A numerical example and its limits}

Take \(E=\{2,3\}\), \(r_0=5,\ l=11,\ g=2\) and
\(\beta=\Delta=198\). At \(t=0\) we get \(F=G=1\).
With
\[
 P=1597,\qquad A=P+392\cdot198^{32},\qquad
 R=A^2+(198P)^2
\]
both \(P,R\) are prime and \(R\) has 153 decimal digits.
The congruence at 3 follows from
\(784/P\equiv1\bmod3\), and \(G=1\) removes the other
congruence. The formulas in Lemma~\ref{lem:pair134} give
the point directly. This example illustrates the arithmetic
conditions independently of the asymptotic size window.

The script \path{verification134/verify134pair.py} uses
the APRCL test in FLINT~\cite{Flint134}. It replaces \(C\)
by its least nonnegative representative \(C_*\) modulo \(m\).
One adds \((C_*-C)/m\) to its \(V\) to recover the present
coordinate. It checks 6,081 input fibres modulo primes up to
251 and the nonvanishing partial derivative test at all
998,046 points found. With \(\rho=21+34i\) and
\(\pi=A+198Pi\) it checks
\[
 z^{-1}=i^k(\rho/\bar\rho)^a(\pi/\bar\pi)^b,\qquad
 0\le k<4,\quad |a|,|b|\le20,\quad t\in\{-1,0,1\}.
\]
The only hit among these 20,172 trials is
\((t,a,b,k)=(0,0,-1,0)\). This finite check does not
establish uniqueness on unrestricted exponents for this
particular pair. The general construction tests full lists
and may select a different pair.

\section[Counts, degree and dimension]{Exact counts and the number of unknowns}
\label{sec:gaussapps134}

\begin{corollary}\label{cor:univ134}
For one choice of \(S\) in Theorem~\ref{th:cubic134},
every computably enumerable subset of \(\Z^k\), \(k\ge1\),
has a definition over \(B_S\) by a single integer equation
with exactly two witnesses of total witness degree three.
There is exactly one witness pair on the set and none
elsewhere in \(B_S^k\). This holds simultaneously on every
unital subring containing \(\Z[1/q:q\in S]\).
\end{corollary}

\begin{proof}
First we need a polynomial on pairs that detects integer
inputs. With \(s=l-1\) as in \eqref{eq:forms134}, set
\[
 a=(5x+1)^2,\quad c=(5y+1)^2,\quad
 H=1+\sum_{j=0}^s a^jc^{s-j},\qquad J_2(x,y)=H^2+a .
\]
We claim that \(J_2(x,y)\in\Z\) for \(x,y\in B_S\)
forces \(x,y\in\Z\). Work in a finite layer. At a pole of
one of the coordinates above \(q\in S\), let
\(M=\max(|a|_q,|c|_q)>1\). The homogeneous sum has absolute
value \(M^s\). In case of a tie use the absence of primitive
\(l\)-th roots in the residue field, and \(q\ne l\).
Thus \(|J_2|_q=M^{2s}>1\), impossible. It follows that
\(x,y,H\) are algebraic integers.

For each real embedding and \(N=J_2\) we have
\(0\le\sqrt N-H=a/(\sqrt N+H)<1/2\), since \(H>a\).
All conjugates of \(H\) lie in one interval of length
less than one, so \(H\) is a rational integer. Otherwise
the difference of two distinct conjugates has nonzero
integral norm of modulus less than one. Hence \(a=N-H^2\)
is rational, and \(c\) is determined by strict increase
of the sum in \(c\ge0\). Conjugates of \(5x+1\) differ
at most by a sign. Both signs cannot be 1 modulo 5.
The same holds for \(5y+1\), hence \(x,y\in\Z\).
This argument also proves injectivity on \(\Z^2\) by
recovering \(H,a,c\) and the signs. Iterate \(J_2\) to
obtain \(J_k\), taking \(J_1(x)=x\).

Enumerate programs printing pairs of integer tuples and
natural numbers, with a specified positive tuple length
\(k\) for each program \(d\). Whenever program \(d\)
prints \((\mathbf x,j)\), enumerate
\[
                  (2^d(2J_k(\mathbf x)+1),j)
\]
into the single relation \(W\). The 2-adic order separates
the programs. Substitute the first coordinate into \(t\)
in \eqref{eq:cubic134}. If it is an integer over \(B_S\),
then \(J_k(\mathbf x)\) is rational and integral away
from 2, and it is integral at 2 since \(2\notin S\).
Thus the preceding recovery applies. Taking the program
that prints exactly the required tuples with \(j=0\)
proves the assertion.
\end{proof}

In particular one can take the set to be all of \(\Z\).
For the undecidability assertion choose instead a fixed
computably enumerable nonrecursive set. Membership reduces
to solubility of the resulting binary cubic at an integer
input. A univariate polynomial over any finite layer can
be factored and its roots tested for integrality off \(S\).
Over \(B_S\) one can also decide the univariate problem.
For coefficients in \(H_n\) and degree \(d\ge1\), any root
in \(K\) generates over \(H_n\) a field of degree \(j\le d\)
supported on \(E\). It must be \(H_{nj}\) by uniqueness
of finite subfields of each degree. Factor over these
finitely many layers and test the resulting roots.
The zero and constant polynomials are immediate.

\subsection{The lower degree over finite layers}

\begin{proposition}\label{prop:binary134}
For the support just constructed, binary equations of degree
at most two are decidable over
\(B_S\cap H_n=\mathcal O_{H_n}[1/q:q\in S]\), uniformly
in \(n\). Thus the degree three bound in two unknowns is
sharp at every such layer.
\end{proposition}
\begin{proof}
Write \(k=H_n\), \(A=\mathcal O_k[1/q:q\in S]\).
Complete squares and diagonalise the quadratic part.
Clearing denominators in the affine change of variables
gives a lattice coset in \(A^2\) containing the translate
of \(mA^2\) for some nonzero integer \(m\) (clear the
inverse matrix as well). Enumerate the allowed residues
modulo \(mA^2\) and treat each coset separately. Quotients
by nonzero integral ideals are computed by omitting the
inverted primes. Clear denominators in the new equation.
If a radical coordinate has nonzero linear coefficient
\(\lambda\), test the equation in that coset modulo
\(m\lambda A\). Changing the coordinate by a multiple
of \(m\) then corrects the entire error. If a coordinate
is absent, use the univariate test with the prescribed
residue. In rank two the equation has the form
\[
          a y_1^2+b y_2^2=c,\qquad ab\ne0 .
\]
For \(c=0\) test the origin and, in the split case, the
two lines by linear congruences. Otherwise use the quadratic
\'etale algebra \(L=k[\theta]\), \(\theta^2=-ab\),
and \(z=ay_1+\theta y_2\) of norm \(ac\). In the split case
use the two factors of \(k\times k\). The lattice of
permitted \(z\)'s away from \(S\) is an integral coset
condition modulo \(M\mathcal O_L\) for a computable integer
\(M>0\), since the change has full rank. This means a
finite union of residue classes there.

Put into a finite set of places the divisors of \(Mac\),
all ramified places and those ramifying in the Galois
closure over \(\Q\) of the ray class field of modulus
\(M\) of \(L\) (of \(k\) in the split case).
Outside this set, a nonzero order is possible only over an
inverted split place, and the two orders there are \(j,-j\).
Record the ray class of the first prime \(\mathfrak P\),
allowing either choice in a field. In the product case
use the class of the base prime. By ray class reciprocity
\cite[Chapter V]{MilneCFT} the occurrence of a given class
is a Frobenius condition. Indeed in a Galois closure require
a Frobenius representative that fixes \(L\) over \(k\)
and restricts on its ray class field to the required Artin
element. In the product case just take that Artin element.
The construction in Theorem~\ref{th:cubic134} decides these
conditions even with any finite exclusions, since every
compatible class occurs infinitely often. Find one inverted
split representative outside the finite set for each
available class.

For another prime \(\mathfrak P\) of the same class as
\(\mathfrak P'\), write
\(\mathfrak P'/\mathfrak P=(\eta)\), \(\eta\equiv1\bmod M\).
Multiply \(z\) by \((\eta/\bar\eta)^j\) to transfer the
two orders to the representative without disturbing the
residues or norm. In the product use \((\eta^j,\eta^{-j})\).
It now suffices to allow a finite support of inverted places.
Off this support the nonnegative orders have prescribed
residue-degree weighted sums, so enumerate the finitely many
possible ideals there. Test principality in the localisation
by the ideal class group modulo the classes of the inverted
primes. A generator is determined up to a localised unit.
Generators of the unit group are obtained from ordinary
units and relations on the inverted ideal classes. Matching
the norm is a linear system in their exponents in a finitely
generated multiplicative group, calculated using prime
orders and ordinary units. For each solution lattice check
the residues by the finite images of its generators at
the noninverted divisors of \(M\). This terminates, and
all the transfers used only inverted primes.
\end{proof}

\subsection{Three and four unrestricted coordinates in the ring}

\begin{theorem}\label{th:surface134}
Use the same \(S\) as in Corollary~\ref{cor:univ134}.
Let \(h=1\) or \(2\), \(k\ge1\), and let
\(W_0\subseteq\Z^k\times\Z^h\times\mathbb N\)
be computably enumerable. There is an integer polynomial
in the parameters \(\mathbf e\) and \(h+2\) unknowns
\(\mathbf y,X,V\) such that, for each integer input
\(\mathbf e\), its zeros over \(B_S\) are in bijection with
the pairs \((\mathbf y,j)\) for which
\((\mathbf e,\mathbf y,j)\in W_0\), preserving \(\mathbf y\).
Every such zero is rational. The statement holds simultaneously
in every unital subring containing \(\Z[1/q:q\in S]\).
Each fibre is a smooth geometrically integral rational
hypersurface, with a Zariski dense set of rational points
integral simultaneously at any prescribed finite set of primes.
\end{theorem}
\begin{proof}
Use the program for \(W_0\) and substitute
\(t=2^d(2J_{k+h}(\mathbf e,\mathbf y)+1)\).
The preceding recovery gives the bijection. The smoothness
test in \(X,V\) is unchanged, including after reduction.
Over characteristic zero the coefficient of \(V\) is a
nonzero polynomial in \(X,\mathbf y\). Its factor
\(r^2+f^2\) is coprime to the constant term. No irreducible
factor of \(m(t)\) divides the constant term either, by
\eqref{eq:crt134} or by comparing coefficients in \(r\).
Thus the linear equation in \(V\) is primitive over the
algebraic closure. Its graph over a dense open subset of
the other coordinates gives rationality. For every integral
\(\mathbf y\) the local construction gives infinitely many
values of \(X\), and the integral tuples are Zariski dense.
\end{proof}

For a program printing all \((\mathbf y,j)\) after a given
machine halts and none otherwise, the positive fibres have
Zariski dense ring points. Indeed each integral \(\mathbf y\)
has infinitely many distinct \(X\)'s, by the distinct prime
denominators. This gives undecidability of existence,
finiteness and Zariski density with three or four unknowns
on these rings. Taking just \(\mathbf y=0\) and \(j=0\)
on the positive inputs gives the promise of at most one point.

There is also a low-degree version if exact counts are dropped.
At the integer code \(t\) of the input use
\[
       \mathcal C(t,X,YZ)=0,\qquad
       \mathcal C(t,X,YZ+U^2)=0 .
\]
Both have degree four in the unknowns. They are geometrically
integral by primitivity in \(Z\), and rational by solving
for \(Z\). At a singular point the derivatives in the
product variables force \(Y=Z=0\) and \(U=0\) if present,
since the norm is nonzero. The \(X\)-derivative forces
\(r=0\), giving \(Cf^2=1\), impossible since \(C<0\).
Every original point lifts with \(Y=1\), \(U=0\) if present.
With infinitely many original points, vary \(Y\) over
the infinitely many units and \(U\) over the integers to
obtain density. The finite-place assertion follows in
the same way by varying nonzero integral \(Y\) prime to
the given primes. These quartics have the same undecidable
existence question over the stated rings.

\subsection{Scope}

For the constructed supports, solvability becomes undecidable
already for two unknowns on rational affine curves. The
factorisation of a norm in the Gaussian integers is used
to select the two allowed denominators. Over \(\Z\) the
same cubic has no point at any integer input by
Lemma~\ref{lem:list134}. In particular these equations
give no reduction to three or four unrestricted ordinary
integers. The quadratic decision argument above concerns
finite layers only.

\section[Partial inversion]{Extra denominator ideals over large sets of rational primes}
\label{sec:partial135}

Use the data of Theorem~\ref{th:cubic134} and
Section~\ref{sec:gaussmain134}. The following enlargement
does not alter the set of ordinary rational denominators.
The extra primes need not be sparse or selected by a search
for good pairs.

\begin{proposition}\label{prop:partial135}
Let \(H\subseteq K\) be any subfield. Let \(I\) be any set
of rational primes \(q>\beta\), \(q\equiv3\bmod4\).
For each finite layer \(H_n\subseteq H\) assume the residue
degree \(a_n(q)\) of \(q\) in \(H_n\) is odd and satisfies
\[
                         q^{a_n(q)}\not\equiv1\bmod l .
\]
Put \(B=\mathcal O_H[1/q:q\in S\cup I]\). Then every point
of \(\mathcal C(t,X,V)=0\) over \(B\) is rational, including
the input \(t\). Consequently on every unital subring
\(D\subseteq B\) with \(D\cap\Q=\Z[1/q:q\in S]\) the full
solution set is exactly that of Theorem~\ref{th:cubic134}.
The two-witness definitions of Corollary~\ref{cor:univ134}
also work on \(D\). For the count on each fixed ordinary
integer fibre one may drop the condition modulo \(l\).
\end{proposition}
\begin{proof}
Work in a finite layer \(M=H_n\subseteq H\) containing
the point. Write \(x=r+if,\ \bar x=r-if,\ z=x/\bar x\).
Every prime of \(M\) over \(q\in I\) is inert in \(M(i)/M\),
since its residue cardinality is three modulo four. The
orders of \(x\) and \(\bar x\) agree there, regardless of
their sizes. Thus \(z\) has zero order there. Outside
\(S\cup I\), the equation gives zero order for both factors.
The primes over \(S\) in \(M(i)\) are individually fixed
by every \(\sigma\in\operatorname{Gal}(M/\Q)\) extended to
fix \(i\). It follows that \(\sigma z/z\) is an ordinary
unit. The argument at 3 and the archimedean places in
Lemma~\ref{lem:descent134} yields \(z\in\Q(i)\), hence
\(r/f\in\Q^\times\). This suffices for a fixed integer input.

For a varying input the quotient \(u=\sigma f/f\) need
not be an ordinary unit a priori. At every prime over
\(I\) the condition on \(q^{a_n(q)}\) gives the local
equality \eqref{eq:nozero134}, by the same reduction or
leading term argument. Thus there and at primes over
\(S\), the order of \(f\) is nonpositive. At all other
finite places \(f\) is integral, and at all infinite
places \(f>1\). It follows that
\[
 h(f)=\frac1n\sum_{\mathfrak p\nmid S\cup I}
       \operatorname{ord}_{\mathfrak p}(f)\log N\mathfrak p
       \ge\log\Delta .
\]
At every place outside \(S\cup I\), \(x\) and \(\sigma x\)
are units. Since \(r/f\) is rational, \(u=\sigma x/x\) is
a unit there. At any such place where \(f\) has positive
order, \(r\) is a unit and
\[
 (\sigma r)^2-r^2=r^2(u^2-1)
                 \equiv0\pmod{f^{32}}
\]
by \eqref{eq:squares134} and its conjugate. If \(u^2\ne1\),
the positive finite orders alone therefore give
\(32h(f)\le h(u^2-1)\le4h(f)+\log2\), a contradiction.
Positivity yields \(u=1\). As in Lemma~\ref{lem:descent134},
the divided difference at 2 forces \(\sigma t=t\).
All coordinates are rational. Intersection with \(D\)
proves the count in the proposition, since all prescribed
points already have coordinates in \(\Z[1/q:q\in S]\).

For the tuple assertion, at every possible pole of an input
coordinate the residue field still has no primitive
\(l\)-th root of unity. Thus the highest homogeneous part
in the pairing polynomial of Corollary~\ref{cor:univ134}
does not vanish there. Its denominator test, the real
embedding argument and the sign test at 5 all apply, since
\(2,5\notin S\cup I\).
\end{proof}

\begin{corollary}\label{cor:partial135}
Fix any finite layer \(H_n\). One may enlarge its
localisation by a recursive set of prime ideals so that
the total natural density of the inverted prime ideals
is
\[
                    \frac{n-1}{2n}\left(1-\frac1{l-1}\right).
\]
All exact counts and the two-witness definitions persist.
The density can be arbitrarily close to \(1/2\) by choosing
\(n,l\) sufficiently large. For the counts at ordinary
integer inputs alone the factor \(1-1/(l-1)\) may be omitted.
\end{corollary}
\begin{proof}
Take all \(q>\beta\) splitting completely in \(H_n\) with
\(q\equiv3\bmod4\) and \(q\not\equiv1\bmod l\).
Invert all but one of the \(n\) primes over each \(q\),
retaining for instance the first in an effective ordering.
The rational intersection is unchanged. The fields
\(H_n\) and \(\Q(i,\zeta_l)\) are disjoint. Indeed \(H_n\)
is unramified at \(l\), and the fixed field of inertia at
\(l\) in the latter field is \(\Q(i)\), whose intersection
with the real field \(H_n\) is \(\Q\). By Chebotarev the
selected rational primes have density
\((1-1/(l-1))/(2n)\). Each contributes \(n-1\) prime
ideals of the same norm. The prime ideal theorem gives
the claimed natural density by norm, since \(S\) contributes
density zero. For the last assertion drop the restriction
modulo \(l\).
\end{proof}

For example, on the compositum of the odd directions of
the tower one can take all \(q>\beta\) with \(q\equiv3\bmod4\)
and \(r_0\mid\operatorname{ord}_l(q)\). Every finite
residue degree divides an odd integer supported on \(E\).
One may retain a single compatible place above each such
\(q\), allowing arbitrary denominators at all other places
above it. The count depends only on the rational intersection.
The sparse set \(S\) is still required. This does not yield
a representation on \(\mathcal O_H\) itself.

\section[Partial inversion without a congruence cutoff]{Exact counts with additional denominator ideals}
\label{sec:fullpartial135}

The restriction modulo \(l\) in Proposition~\ref{prop:partial135}
can be removed by changing only the input polynomial and
the relation used to construct \(S\). The degree in the
two witnesses stays three. We will also choose the retained
prime ideals so as to preserve decidability in degree two.

\begin{theorem}\label{th:fullpartial135}
There is a single recursive support \(S\) as sparse as in
Theorem~\ref{th:cubic134} with the following property.
Take any subfield \(H\) of the tower. Let \(I\) consist of
any primes \(q>\beta\) congruent to three modulo four with
odd residue degree in every finite layer of \(H\).
For every unital subring
\[
 D\subseteq\mathcal O_H[1/q:q\in S\cup I],\qquad
 D\cap\Q=\Z[1/q:q\in S],
\]
the two-witness definitions of Corollary~\ref{cor:univ134}
and the exact counts on smooth rational hypersurfaces
of Theorem~\ref{th:surface134} hold, with the same defining
equations for all these rings. In particular one can take
all \(q>\beta\) congruent to three modulo four on the
compositum of the odd directions of the tower.
\end{theorem}

\begin{proof}
Take \(\beta=\Delta^2\) in \eqref{eq:forms134}, so
\(\beta>l^2\). Restrict the input of \(\mathcal C\) to
\[
                       t=-(5T+1)^2 .
\]
At any added prime the residue field has cardinality three
modulo four. When \(T\) is integral, \(\beta t\) reduces
to zero or to a nonsquare. Every element of odd order is
a square. In particular \(D_l(\beta t)\) is nonzero in
residue, since \(q\ne l\). If \(T\) has a pole the leading
term gives the absolute value. This proves
\(|F(t)|_q=\max(1,|t|_q)^s\) at all the added places.
Only this equality for \(F\) is needed in the descent.
In particular the congruence involving \(G\) is used
outside \(S\cup I\) only.

The proof of Proposition~\ref{prop:partial135} now shows
that \((t,X,V)\) is rational. Since the three entries
belong to \(D\), they lie in \(\Z[1/q:q\in S]\).
Theorem~\ref{th:cubic134} then gives \(t\in\Z\) and the
complete list of pairs prescribed at this input.
Thus \(5T+1\) is an algebraic integer. Its conjugates
cannot differ by a sign, since all are one modulo five
and \(T\) is integral above five. It follows that \(T\)
is rational, integral away from five and integral at five.
The map \(T\mapsto-(5T+1)^2\) is injective on \(\Z\).

For tuples replace the pairing of Corollary~\ref{cor:univ134}
by
\begin{equation}\label{eq:pair135}
 \begin{aligned}
 a&=(5x+1)^2,\quad c=(5y+1)^2,\quad A=a^4,\quad B=(a^2+c^2)^2,\\
 H_0&=1+\Phi_{2l}(A,B),\qquad J=H_0^2+a,\qquad
 \Phi_{2l}(A,B)=\frac{A^l+B^l}{A+B}.
 \end{aligned}
\end{equation}
The quotient denotes the homogeneous polynomial, including
at \(A+B=0\). Suppose \(J\in\Z\). At a pole of either
coordinate set \(M_0=\max(|a|,|c|)>1\) in the local
absolute value. Then \(\max(|A|,|B|)=M_0^4\), even if
the two terms in \(a^2+c^2\) cancel. A cancellation of
the top form would require \(-A/B\) to reduce to
a primitive \(l\)-th root of unity. This is excluded at
the old primes by \eqref{eq:allowed134} and the residue
degrees there. At the new primes the quotient in a tie
is minus a square, again impossible. Thus
\(|H_0|=M_0^{4(l-1)}\), contradicting integrality of \(J\).

At every real embedding \(B\ge A\ge0\). For fixed \(A\)
the quotient in \eqref{eq:pair135} increases strictly in
\(B\ge A\), since the numerator of its derivative is
\((l-1)B^l+lAB^{l-1}-A^l\), positive for \(B>0\).
Hence \(H_0\ge1+A^{l-1}>a\). As before
\(0\le\sqrt J-H_0<1/2\), so \(H_0\) is an ordinary
integer. The value of \(a\) is recovered from \(J\).
Strict increase in \(B\) and then in \(c\ge0\) recovers
\(c\). The signs are fixed modulo five, so \(x,y\)
are ordinary integers. The same recovery proves injectivity.

Iterate this pairing to obtain \(J_k\) and use
\(T=2^d(2J_k+1)\) for program \(d\). Once \(T\) is an
integer, integrality at two and the displayed identity
give \(J_k\in\Z\). In constructing \(S\) encode each
printed pair with first coordinate \(-(5T+1)^2\).
This is one computably enumerable relation for all programs,
and the preceding descent and injectivity give the counts
on every \(D\). In the hypersurface assertion use the same
encoding on the input and the free output coordinates
together. The smoothness proof uses the derivatives in
\(X,V\), which are unaffected by input substitution.
The primitivity, rationality and density arguments of
Theorem~\ref{th:surface134} apply since the new input is
nonconstant in the free coordinates. The degree-four
existence variants there also persist.
\end{proof}

\begin{theorem}\label{th:sharpdensity135}
In every finite layer \(H_n\) there is a recursive set of
inverted prime ideals of natural density, by norm,
\[
                             \frac{n-1}{2n}
\]
for which Theorem~\ref{th:fullpartial135} holds and binary
quadratics remain decidable. In particular undecidability
in two variables starts in degree three on these rings.
The construction and the quadratic decision procedure
are uniform in the layer.
\end{theorem}

\begin{proof}
For \(n=1\) use Proposition~\ref{prop:binary134}.
For \(n>1\) take all rational primes \(q>\beta\) congruent
to three modulo four that split completely in \(H_n\).
Invert exactly \(n-1\) of their primes, together with the
old support over \(S\). One retained place keeps \(1/q\)
out of the ring. Since \(H_n\) is totally real and Galois,
the rational primes just chosen have density \(1/(2n)\)
by Chebotarev applied to \(H_n(i)\). Every inverted prime
above such a \(q\) has norm \(q\). The prime ideal theorem
and the sparsity of \(S\) give the density in the statement.

We specify which place to retain. For a finite Galois
extension \(L/H_n\) and a conjugacy class in its Galois
group, take a Galois closure \(M/\Q\) containing \(L,i\).
Test in the finite group whether some element fixing \(H_n\)
induces the required class on \(L\) and moves \(i\).
This test is necessary for all the new primes away from
ramification in \(M\). It is sufficient for infinitely
many choices of a prime of \(H_n\) above such rational
primes, by Chebotarev for \(M/\Q\) and the choice of
a prime above the rational prime. Indeed the residue
degree in \(H_n\) is one.

Enumerate the compatible requests with repetitions, including
the trivial extension. For each, search past all previous
rational primes used in this construction for a new
unramified choice realising it. Require the identified
prime ideal to be among those inverted, retaining any
one of the other \(n-1\) ideals. At skipped rational
primes of the prescribed type retain the first ideal in
a fixed effective order. The search terminates at every
stage and passes every bound. This makes membership
recursive. Every compatible class still occurs infinitely
often. Any ramified exceptions in a test can be handled
individually.

For the old primes use Theorem~\ref{th:cubic134}.
Thus for the union, occurrence of Frobenius classes away
from any given finite set is decidable. This is exactly
the support information used in the ray class argument
of Proposition~\ref{prop:binary134}. Applying that argument
gives the asserted decision procedure.
\end{proof}

For example the layer of degree \(8\) gives density
\(7/16\). The densities tend to \(1/2\) with the layer
degree. The construction continues to depend on the
sparse rational support \(S\), and it gives no such
conclusion for an unlocalised ring of integers.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}